\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo}
\usepackage[scaled=.90]{helvet}
\usepackage{courier,upquote}
\DeclareEncodingSubset{TS1}{pcr}{0}
\usepackage{microtype}
\usepackage[margin=28mm,top=28mm,bottom=27mm,headheight=15pt,headsep=10mm,footskip=13mm]{geometry}
\usepackage{booktabs,tabularx,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr,titlesec,xurl}
\usepackage{hyperref}
\definecolor{ink}{HTML}{173146}
\definecolor{sea}{HTML}{006D68}
\definecolor{muted}{HTML}{4E616C}
\definecolor{sand}{HTML}{AE512C}
\definecolor{pale}{HTML}{E4F2EF}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={A holomorphic left inverse and the Riemann mapping theorem in Metamath},
 pdfauthor={Mingli Yuan},pdfsubject={Complex analysis and formalized mathematics}}
\newcommand{\commithash}{c82a38c7c2ff4c8ee54443dccb89c6a484b026b8}
\newcommand{\repo}{https://github.com/epistemic-frontier/riemann-mapping-theorem}
\newcommand{\filelink}[2]{\href{\repo/blob/\commithash/#1}{#2}}
\newcommand{\mm}[2]{\filelink{proofs/#1.mm}{\texttt{#2}}}
\newcommand{\source}[1]{\par\smallskip{\small\noindent\textcolor{muted}{\sffamily Formal landmarks\quad}#1\par}}
\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}

\newcommand{\A}{\mathcal A}
\newcommand{\Om}{\Omega}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm i}
\newcommand{\cir}{\mathcal C}
\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\linehead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{ink}#1}\enspace}
\newcommand{\runhead}[1]{\fancyhead[R]{\small\sffamily\color{muted}#1}}
\newcommand{\divider}{\par\noindent{\color{sea}\rule{\linewidth}{0.6pt}}\par}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.7em}{}
\titlespacing*{\section}{0pt}{0pt}{10pt}
\newtheoremstyle{marked}{9pt}{7pt}{\itshape}{}{\sffamily\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{marked}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\fancypagestyle{opening}{\fancyhead{}}
\setlist{noitemsep,topsep=4pt,leftmargin=1.6em}
\begin{document}
\thispagestyle{opening}
{\noindent\sffamily\small\color{sea}COMPLEX ANALYSIS \hfill FORMALIZED MATHEMATICS\par}
\divider
\vspace{6pt}
{\noindent\fontsize{23}{27}\selectfont\bfseries\color{ink}
A holomorphic left inverse and the\\
Riemann mapping theorem in Metamath\par}
\vspace{8pt}
{\noindent\large Mingli Yuan\par}
{\noindent\small\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}\par}
\vspace{10pt}
\begin{list}{}{\leftmargin=1em\rightmargin=1em}
\item\small \textbf{Abstract.}
We present a Metamath proof of the Riemann mapping theorem. After embedding the source in the unit disk, we keep a holomorphic left inverse defined on the whole disk as part of each candidate. This gives a closed condition under paired local uniform convergence. A quadratic Blaschke product corrects any omitted point while strictly increasing the modulus at a second marked point. The two maps of an extremal pair are therefore inverse biholomorphisms. We derive the required compactness from the estimate $|h'(0)|\leq 8$ for holomorphic disk self-maps, proved with square contours. The verified endpoint uses 966 project statements including itself and adds no axioms to the pinned \texttt{set.mm}. We also give a separate quantitative bound for corrections selected from a fixed Cayley sublevel set.
\end{list}
\section{The invariant behind the proof}\label{sec:intro}
Write $\D=\{z\in\C:|z|<1\}$. A domain is a nonempty connected open set.
\begin{thm}[Riemann mapping]\label{thm:rmt}
If $D\subsetneq\C$ is a simply connected domain, there is a bijection $F:D\to\D$ such that both $F$ and $F^{-1}$ are holomorphic.
\end{thm}
The question that led to this proof concerned a particular way of locating omissions by four readings in a Cayley model. When an omission is found, an inverse branch expands the current image. The quadratic Blaschke product it inverts is defined on the \emph{whole} disk. Keeping the latter map through successive corrections suggests a different extremal family.

Suppose for now that $0\in\Om\subseteq\D$. Factor the inclusion $\iota:\Om\hookrightarrow\D$ as
\[
   \Om \xrightarrow{\ f\ } \D \xrightarrow{\ g\ } \D,
   \qquad g\circ f=\iota,\qquad f(0)=0 .
\]
Why is the final target in this diagram the full disk? At the start $g$ is the identity on $\D$, even when $\Om$ is much smaller. At a maximum of $|f(x)|$ for a single $x\ne0$, we will prove that $g(\D)=\Om$.

Beardon~\cite{Beardon} already maximizes two-point hyperbolic separation. Our emphasis is the factorization of the inclusion and the role of its second map in the limit. The formal endpoint asserts existence, without prescribing a base point or derivative. The scanning question returns in Section~\ref{sec:levels}.

\newpage
\runhead{The extremal pair}
\section{Why maximize over pairs?}\label{sec:pairs}

Throughout this section $\Om$ is a domain with $0\in\Om\subseteq\D$. For any such domain $V$, let $\mathcal N(V)$ consist of the holomorphic maps $V\to\D$ fixing zero. Call a pair \emph{admissible} on $\Om$ if
\begin{equation}\label{eq:pair}
  f\in\mathcal N(\Om),\qquad g\in\mathcal N(\D),\qquad
  g(f(y))=y\quad(y\in\Om).
\end{equation}
Write $\A(\Om)$ for this family. We have $(\iota,\id_{\D})\in\A(\Om)$. Every first component is injective by applying $g$ to an equality of values. The last equation at $y=0$ already forces $g(0)=0$.

\begin{lem}[Attainment]\label{lem:max}
Suppose every sequence in each of $\mathcal N(\Om)$ and $\mathcal N(\D)$ has a subsequence converging locally uniformly to a member of the same family. For $x\in\Om\setminus\{0\}$, the set
\[
    S_x=\{\,|f(x)|:(f,g)\in\A(\Om)\,\}
\]
has a greatest element $M_x$, with $|x|\leq M_x<1$.
\end{lem}
\begin{proof}
Choose a sequence of pairs whose scalar values tend to $\sup S_x$. Extract a subsequence for the first components and a further subsequence for the second. Call the limits $f$ and $g$. Fix $y\in\Om$. Because $f(y)\in\D$, a closed disk $K\subset\D$ centered at $f(y)$ with positive radius contains all sufficiently late $f_n(y)$. Thus
\begin{align*}
 |g_n(f_n(y))-g(f(y))|
 &\leq \sup_{w\in K}|g_n(w)-g(w)|\\
 &\quad{}+|g(f_n(y))-g(f(y))|\longrightarrow0 .
\end{align*}
It follows that $g(f(y))=y$. The pair is admissible and attains the supremum. Its value is less than one, and the initial pair gives the lower bound.
\end{proof}

This proof simultaneously keeps the limit injective and constructs its inverse on the image. Only pointwise convergence of $f_n$ is used in the displayed estimate. Uniform convergence of $g_n$ near the moving argument is the crucial additional fact.

\linehead{The remaining algebra.}
Suppose that for a missing value of $f$ we can find $q\in\mathcal N(\Om)$ and $B\in\mathcal N(\D)$ with
\begin{equation}\label{eq:factor}
  B\circ q=f,\qquad |B(w)|<|w|\quad(0\ne w\in\D).
\end{equation}
Then $(q,g\circ B)$ is admissible. As $f(x)\ne0$, also $q(x)\ne0$ and $|q(x)|>|f(x)|$. This contradicts maximality. Once $f$ is onto, for $w=f(y)$ we have $g(w)=y\in\Om$, so $g$ is exactly its inverse.

\source{\mm{pair}{rmpairup}, \mm{jointall}{rmjointall}, \mm{rmbllimall}{rmbllimcand},
\mm{seqnormal}{rmjointcl}, \mm{bounded}{rmmaxbh}.}

\newpage
\runhead{The initial embedding}
\section{Two uses of a square root}\label{sec:embed}
We first construct the bounded domain required in Section~\ref{sec:pairs}. The same lifting argument will also supply the correction in~\eqref{eq:factor}.

\begin{lem}[Pointed square root]\label{lem:root}
Let $V\subseteq\C$ be a simply connected domain, $u:V\to\C\setminus\{0\}$ holomorphic, $y_0\in V$ and $v_0^2=u(y_0)$. There is a holomorphic $v$ on $V$ such that $v^2=u$ and $v(y_0)=v_0$.
\end{lem}
\begin{proof}
Squaring covers the punctured plane. Indeed, about each nonzero value take an open neighborhood on which a rotation brings the values into a right half-plane. There one obtains a continuous square root of $a+\ii b$ by taking its real part to be $c=\sqrt{(\sqrt{a^2+b^2}+a)/2}>0$ and its imaginary part to be $b/(2c)$. Undo the rotation with a fixed square root of its inverse. The two sections are opposite, and their images are open. For a section $\sigma$ on $U$, the corresponding sheet consists of the $w$ with $w^2\in U$ and $w+\sigma(w^2)\ne0$.

An open plane domain is locally path connected. The lifting theorem for coverings, \texttt{cvmlift3} in \texttt{set.mm}, gives a continuous lift $v$ with the prescribed initial value. Near each $y\in V$, $v(z)+v(y)$ stays nonzero. For $z\ne y$ in this neighborhood,
\[
   \frac{v(z)-v(y)}{z-y}
   =\frac{u(z)-u(y)}{z-y}\,\frac{1}{v(z)+v(y)}
   \longrightarrow \frac{u'(y)}{2v(y)} .
\]
\end{proof}

\begin{prop}[Bounded embedding]\label{prop:embed}
Every domain $D$ in Theorem~\ref{thm:rmt} is biholomorphic to a simply connected open set $\Om\subseteq\D$ containing zero.
\end{prop}
\begin{proof}
Pick $p\notin D$ and $z_0\in D$. Use Lemma~\ref{lem:root} to choose $h$ with $h(z)^2=z-p$. Put $E=h(D)$. The polynomial $P(w)=w^2+p$ inverts $h$ on $E$. It gives the description
\[
 E=\{w:P(w)\in D,\quad w+h(P(w))\ne0\}.
\]
Indeed, every $w$ with $P(w)\in D$ is one of the two opposite roots. Thus $E$ is open, $h$ is a biholomorphism onto $E$, and $E\cap(-E)=\varnothing$.

Put $c=-h(z_0)$ and choose $\rho>0$ so that the open disk of radius $\rho$ about $c$ lies in $-E$. Then $k(z)=(\rho/2)/(h(z)-c)$ has modulus at most $1/2$. With $\tau=k(z_0)$ the map
\[
             z\longmapsto \frac{\tau-k(z)}{1-\bar\tau k(z)}
\]
is a biholomorphism onto an open subset of $\D$ containing zero. Both fractional linear maps have holomorphic inverses on their images. Simple connectivity transfers by the resulting homeomorphism.
\end{proof}
\source{\mm{square}{rmexsqcov}, \mm{rmmbhol}{rmmbhol}, \mm{rootrange}{rmanhbh},
\mm{embedjoin}{rmembed}, \mm{connect}{rmanbhes}.}

\newpage
\runhead{The omitted value}
\section{A correction on the fixed source}\label{sec:factor}

For $0<t<1$ put $m_t(w)=(t-w)/(1-tw)$. This is an involution of $\D$. Its elementary metric identity is
\begin{equation}\label{eq:metric}
  1-|m_t(w)|^2=\frac{(1-t^2)(1-|w|^2)}{|1-tw|^2}.
\end{equation}

\begin{prop}[Correction]\label{prop:correct}
Let $\Om$ be as in Proposition~\ref{prop:embed}. If $(f,g)\in\A(\Om)$ and $a\in\D\setminus f(\Om)$, then there are $B$ and $q$ satisfying~\eqref{eq:factor}. The new pair $(q,g\circ B)$ increases the modulus at every nonzero point of $\Om$.
\end{prop}
\begin{proof}
Write $a=r\xi$ with $0<r<1$ and $|\xi|=1$, and set
\[
  s=\sqrt r,\qquad b=\frac{2s}{1+s^2},\qquad B(w)=w\,m_b(\bar\xi w).
\]
Since $1-b=(1-s)^2/(1+s^2)>0$, formula~\eqref{eq:metric} gives the required strict inequality for $B$. The function $m_r(\bar\xi f)$ has no zeros on $\Om$. Lemma~\ref{lem:root} gives
\[
          H^2=m_r(\bar\xi f),\quad H(0)=s,\qquad q=\xi\,m_s(H).
\]
Here $|H|<1$, so $q$ maps $\Om$ holomorphically to the disk and fixes zero. To verify the factorization, write $u=\bar\xi w$. Cancelling $1-s^2$ in numerator and denominator gives
\begin{equation}\label{eq:identity}
  m_r\big(m_s(u)^2\big)
  =\frac{2su-(1+s^2)u^2}{1+s^2-2su}
  =u\,m_b(u)=\bar\xi B(w).
\end{equation}
At $w=q(z)$ the left side is $m_r(H(z)^2)=\bar\xi f(z)$. The claim follows by the argument after Lemma~\ref{lem:max}.
\end{proof}

Differentiating $B\circ q=f$ at zero gives $q'(0)=f'(0)/b$ because $B'(0)=b$. The argument at $x$ needs neither a choice of derivative phase nor continuity of derivatives under a limiting process.

\linehead{An example with rational values.}
Take $\Om=\{|z|<1/4\}$, $f=\iota$, $g=\id_{\D}$ and $a=1/4$. Then $b=4/5$. At $x=11/64$ the radicand is $4/49$. Continuity along $[0,x]$ selects $H(x)=2/7$, hence $q(x)=1/4$ and $B(1/4)=11/64$. The marked modulus has increased. Although $B(0)=B(4/5)=0$, the chosen branch $q$ is injective because $B\circ q=f$ is.

\begin{proof}[Proof of Theorem~\ref{thm:rmt}, subject to compactness]
Apply Proposition~\ref{prop:embed}, choose $x\ne0$ in the open image, and take a maximizing pair by Lemma~\ref{lem:max}. Proposition~\ref{prop:correct} excludes every omission. Compose the first component with the embedding, and compose their inverses in reverse order. Section~\ref{sec:compact} proves the compactness hypothesis used here.
\end{proof}
\source{\mm{rmblfactor}{rmblfactor}, \mm{rmblas}{rmblstr}, \mm{bounded}{rmcorrect}, \mm{general}{rmglobal}.}

\newpage
\runhead{Square contours}
\section{A square and a punctured square}\label{sec:goursat}

Write $Q(X,Y,R)=[X,X+R]\times[Y,Y+R]$ for a square of side $R>0$ in complex coordinates. The expression for its counterclockwise integral is
\begin{align*}
 \cir(Q,h)={}&\int_X^{X+R}\!\!\big[h(t+\ii Y)-h(t+\ii(Y+R))\big]\dd t\\
 &+\ii\int_Y^{Y+R}\!\!\big[h(X+R+\ii t)-h(X+\ii t)\big]\dd t .
\end{align*}
The proof files use the four integrals separately. Continuity along the four segments suffices for their existence and for the perimeter bound
$|\cir(Q,h)|\leq 4R\sup_{\partial Q}|h|$.

\begin{lem}[Goursat for a square]\label{lem:goursat}
If $h$ is holomorphic on an open set containing $Q$, then $\cir(Q,h)=0$.
\end{lem}
\begin{proof}
Fix $T>0$ and call a square bad if $|\cir(Q,h)|>TR^2$. Quartering cancels the internal edges. A bad square must have a bad child, since the four child areas sum to the parent area. If a bad square exists, repeated selection gives nested bad squares with side lengths tending to zero. They have a common point $p$.

Put $\ell(z)=h(p)+h'(p)(z-p)$. In a sufficiently late square of side $R$, differentiability at $p$ gives
\[
       |h(z)-\ell(z)|\leq (T/8)|z-p|\leq TR/4.
\]
Opposite sides of $\ell$ have constant differences. Their two oriented contributions are $-\ii h'(p)R^2$ and $\ii h'(p)R^2$. Thus the perimeter bound gives $|\cir(Q,h)|\leq TR^2$, a contradiction. Since $T$ was arbitrary the integral is zero.
\end{proof}

\begin{center}
\begin{tikzpicture}[scale=.73,>=Stealth,thick]
 \begin{scope}
 \fill[pale] (1.5,0) rectangle (3,1.5);
 \draw[sea] (0,0) rectangle (3,3) (1.5,0)--(1.5,3) (0,1.5)--(3,1.5);
 \draw[sea,->] (.4,0)--(1.12,0);
 \draw[sea,->] (3,1.9)--(3,2.6);
 \draw[sand,->] (1.4,.34)--(1.4,1.15);
 \draw[sand,->] (1.6,1.15)--(1.6,.34);
 \node[font=\small] at (2.28,.75) {$Q'$};
 \node[font=\small\sffamily,align=left,anchor=west,text=ink] at (3.35,1.5) {Four cells\\one bad child};
 \end{scope}
 \begin{scope}[xshift=7.7cm]
 \fill[pale,even odd rule] (0,0) rectangle (3,3) (1,1) rectangle (2,2);
 \draw[sea] (0,0) rectangle (3,3);
 \foreach \x in {1,2} {\draw[sea!65,thin] (\x,0)--(\x,3) (0,\x)--(3,\x);}
 \draw[sand] (1,1) rectangle (2,2);
 \draw[sea,->] (1.15,0)--(1.85,0);
 \draw[sand,->] (1.85,1)--(1.15,1);
 \fill[ink] (1.5,1.5) circle (2pt);
 \node[font=\small\sffamily,align=left,anchor=west,text=ink] at (3.35,1.5) {Eight cells\\one excluded pole};
 \end{scope}
\end{tikzpicture}
\end{center}
\noindent For the centered square $Q_r=[-r,r]^2$ abbreviate $\cir(Q_r,h)=\cir_r(h)$. If $h$ is holomorphic only on $\D\setminus\{0\}$, divide $Q_r$ into nine equal squares, $0<r\leq1/2$. The outer eight have zero integral by Lemma~\ref{lem:goursat}. Summing just these eight gives
\begin{equation}\label{eq:annulus}
                       \cir_r(h)=\cir_{r/3}(h).
\end{equation}
The inner perimeter runs clockwise in the sum. No segment used here meets the pole.
\source{\mm{aff}{rmlinzero}, \mm{goursnest}{rmgoursnest}, \mm{goursat}{rmgoursat}, \mm{rmblann}{rmblannall}.}

\newpage
\runhead{The derivative estimate}
\section{How much of Cauchy's estimate is needed?}\label{sec:cauchy}

A single non-sharp constant at the origin will control both the maps and their derivative differences. In particular, the proof never needs to evaluate $\cir_r(1/z)$ exactly.

\begin{prop}[Origin estimate]\label{prop:origin}
For every holomorphic map $h:\D\to\D$, we have $|h'(0)|\leq 8$. The value $h(0)$ is unrestricted.
\end{prop}
\begin{proof}
On $\D\setminus\{0\}$ consider the three holomorphic functions
\[
 K(z)=\frac1z,\qquad G(z)=\frac{h(z)-h(0)}{z^2},\qquad
 W(z)=G(z)-h'(0)K(z).
\]
Given $T>0$, differentiability gives $|W(z)|\leq T/|z|$ for all sufficiently small nonzero $z$. For $z\in\partial Q_r$ we have $r\leq |z|\leq 2r$. Consequently $|\cir_r(W)|\leq 8T$ for all sufficiently small $r$. Iterating~\eqref{eq:annulus} down to $r=(1/2)3^{-n}$ gives $|\cir_{1/2}(W)|\leq 8T$. Hence
\begin{equation}\label{eq:ratio}
                \cir_{1/2}(G)=h'(0)\cir_{1/2}(K).
\end{equation}
For $K$, consider the bottom side, parametrized by $z=t-\ii r$. Its contribution to the imaginary part is
\[
       \int_{-r}^r\frac{r}{t^2+r^2}\dd t
              \ \geq\ \int_{-r}^r \frac{1}{2r}\dd t=1 .
\]
On the right side the integrand with respect to $t$ is $\ii/(r+\ii t)$, with the same imaginary part. On the top and left the orientation introduces a minus sign, compensating for the change of sign of the corresponding coordinate. All four contributions therefore agree. Thus $|\cir_r(K)|\geq\operatorname{Im}\cir_r(K)\geq4$. On $\partial Q_{1/2}$ the numerator of $G$ has modulus at most two and $|z^2|\geq 1/4$. The perimeter is four, so $|\cir_{1/2}(G)|\leq 32$. Division in~\eqref{eq:ratio} proves the claim.
\end{proof}

\begin{cor}[A compact derivative estimate]\label{cor:est}
Let $K_0$ be a compact subset of an open set $V$. There are a compact $K_1\subset V$ and a constant $c>0$ such that for holomorphic $u,v:V\to\D$ and $t>0$,
\[
   |u-v|<t\text{ on }K_1
    \quad\Longrightarrow\quad |u'-v'|\leq ct\text{ on }K_0.
\]
\end{cor}
\begin{proof}
Choose $R>0$ so that $K_1=K_0+\overline{D(0,R)}$ lies in $V$. For $z\in K_0$, apply Proposition~\ref{prop:origin} to $w\mapsto (u(z+Rw)-v(z+Rw))/t$. The derivative of this disk self-map at zero is
\[
                   \frac{R}{t}\big(u'(z)-v'(z)\big).
\]
The bound is independent of $z$, giving the assertion with $c=8/R$.
\end{proof}
\source{\mm{rmmbksq}{rmmbksq}, \mm{wcirc}{rmanwcirc}, \mm{rad}{rmradind}, \mm{final}{rmvanish},
\mm{final}{rmorigin8}, \mm{estall}{rmanestA}.}

\newpage
\runhead{From a bound to compactness}
\section{The compactness argument}\label{sec:compact}

\begin{prop}[Normalized compactness]\label{prop:montel}
Let $0\in V\subseteq\D$ be a domain. Every sequence in $\mathcal N(V)$ has a subsequence converging uniformly on compact subsets of $V$ to an element of $\mathcal N(V)$.
\end{prop}
\begin{proof}
We first allow complex-valued limits. Write $f_j$ for the given maps.

\linehead{A common subsequence.}
On any small closed disk in $V$, Corollary~\ref{cor:est} with $v=0$ and $t=1$ bounds $|f_j'|$ independently of $j$. For a segment $[y,z]$ in this disk choose $|\lambda|=1$ so that $\lambda(f_j(z)-f_j(y))$ is real and nonnegative. The real mean value theorem applied to
\[
       t\longmapsto \operatorname{Re}\big(\lambda f_j(y+t(z-y))\big)
       \quad (0\leq t\leq 1)
\]
bounds $|f_j(z)-f_j(y)|$ by the common derivative bound times $|z-y|$. This gives equicontinuity without requiring continuity of the derivatives. Take a countable dense subset $S$ of $V$.

For clarity, the formal extraction fixes a free ultrafilter on the positive integers. For every $s\in S$, compactness of $\overline\D$ gives an ultralimit of $(f_j(s))$. For a countable base of $\overline\D$ take the inverse images of all basic neighborhoods of these limits. This is a countable family of index sets in the ultrafilter. Enumerate the constraints, repeating them if necessary. Choose strictly increasing indices with the $k$th index in the first $k$ sets simultaneously. Each finite intersection is infinite. This yields convergence at every point of $S$.

\linehead{Local uniform convergence.}
Given $\eps>0$ and $y\in V$, choose a neighborhood in which all maps vary by less than $\eps/3$ from their values at a common nearby point of $S$. The selected sequence is eventually $\eps/3$-Cauchy there at that one point. Two triangle inequalities give a uniform $\eps$-Cauchy estimate on the neighborhood. A finite subcover handles any compact subset. Completeness gives a locally uniform limit $L$, with $L(0)=0$ and $|L|\leq1$.

\linehead{Holomorphicity.}
Apply Corollary~\ref{cor:est} to two terms of the subsequence. Uniform Cauchy convergence on $K_1$ gives uniform Cauchy convergence of their derivatives on $K_0$. On an open disk inside such a compact neighborhood the derivatives converge uniformly. The differentiation theorem for uniform limits of derivatives (\texttt{ulmdv}) now identifies the derivative of the pointwise limit. These disks cover $V$.

\linehead{The unit circle.}
Apply the result so far to the sequence $L^n/2$ for $n\geq1$. Here the power is pointwise. These maps fix zero and have modulus at most $1/2$. A subsequential limit $P$ is continuous. At any $y$, its modulus is zero if $|L(y)|<1$, and $1/2$ if $|L(y)|=1$. Since $V$ is connected and $P(0)=0$, only zero occurs. Thus $L(V)\subseteq\D$.
\end{proof}

This proves the hypothesis of Lemma~\ref{lem:max} for $\Om$ and $\D$, completing Theorem~\ref{thm:rmt}. The second application of compactness only used the version with a complex-valued limit.

\source{\mm{diag}{rmdiag}, \mm{arzela}{rmestnormal}, \mm{rmmbcond}{rmmbcond},
\mm{weak}{rmexweak}, \mm{conditional}{rmconditional}.}

\newpage
\runhead{Cayley readings}
\section{Returning to the Cayley levels}\label{sec:levels}

The original question was how to find a missing point. In the disk coordinates of the Cayley model~\cite{Cayley}, put $\xi_j=\ii^j$ for $j=0,1,2,3$. The four half-sums of adjacent readings take the form
\begin{equation}\label{eq:read}
  q_j(w)=\frac{|\xi_j-w|^2}{1-|w|^2},\qquad
  (q_0,q_1,q_2,q_3)=(H-X,H-Y,H+X,H+Y),
\end{equation}
where $(H,X,Y)=(1+|w|^2,2\operatorname{Re}w,2\operatorname{Im}w)/(1-|w|^2)$.
The reciprocals are Poisson kernels. To see the link with the original readings, set $\eta=(-1+\ii)/\sqrt2$, $U\tau=-1/(\tau+\sqrt2)$ and $w=(\tau-\eta)/(\tau-\bar\eta)$ in the upper half-plane. For $a_j=-\operatorname{Re}(U^j\tau)/\operatorname{Im}(U^j\tau)$ one has
\[
  (a_0+a_1)/2=1/(\sqrt2\operatorname{Im}\tau)=q_0(w).
\]
As $w(U\tau)=-\ii w(\tau)$, this proves $q_j=(a_j+a_{j+1})/2$ cyclically.

For $L>1$ define $K_L=\{w\in\D:\max_j q_j(w)\leq L\}$. Completing the square gives
\[
    K_L=\bigcap_{j=0}^3
      \overline{D}\left(\frac{\xi_j}{1+L},\frac{L}{1+L}\right).
\]
The intersection on the right is inside the open disk. Indeed, adding opposite disk inequalities gives $|w|^2\leq (L-1)/(L+1)$. Also $q_j(w)\leq(1+|w|)/(1-|w|)$, so $K_L$ contains the closed disk of radius $(L-1)/(L+1)$. These compact sets exhaust $\D$.

\begin{center}
\begin{tikzpicture}[scale=2.12]
 \draw[muted!60] (0,0) circle (1);
 \begin{scope}
 \foreach \x/\y in {1/0,-1/0,0/1,0/-1}{\clip ({\x/6},{\y/6}) circle (5/6);}
 \fill[pale] (-1,-1) rectangle (1,1);
 \end{scope}
 \foreach \x/\y in {1/0,-1/0,0/1,0/-1}{
 \draw[sea!38,thin] ({\x/6},{\y/6}) circle (5/6);}
 \draw[muted!50,thin] (-1,0)--(1,0) (0,-1)--(0,1);
 \foreach \u in {0,90,180,270}{
 \begin{scope}[rotate=\u]
 \draw[sea,very thick] (.5,-.5) arc[start angle=-36.86989765,end angle=36.86989765,radius=5/6];
 \fill[ink] (.5,.5) circle (.022);
 \end{scope}}
 \fill[sand] (2/3,0) circle (.025);
 \draw[ink,thin] (.5,.5)--(1.15,.65);
 \node[anchor=west,text=ink,font=\small] at (1.15,.65) {$w=(1+\ii)/2,\quad (H,X,Y)=(3,2,2)$};
 \draw[sand,thin] (2/3,0)--(1.15,-.2);
 \node[anchor=west,text=sand,font=\small] at (1.15,-.2) {$w=2/3,\quad q_2(w)=5$};
 \node[anchor=west,text=muted,font=\small\sffamily] at (1.15,-.72) {The four closed disks at level five};
\end{tikzpicture}
\end{center}

\linehead{From a reading to a correction.}
For any admissible pair, $g(a)\notin\Om$ implies $a\notin f(\Om)$ immediately. Indeed $a=f(y)$ would force $g(a)=y$. A failed test on a level boundary therefore supplies an omission. The converse need not hold for a particular point. For instance, in the example of Section~\ref{sec:factor}, after one update $g=B$ maps both $0$ and $4/5$ to zero. The new image contains zero and cannot contain $4/5$ by the left inverse identity.

This distinction explains the separation of roles. The extremal proof can use \emph{any} omitted point. A scan, in contrast, must decide what its tests certify about an entire set. Testing finitely many points of an arc alone cannot certify its image.

\source{\mm{levels}{rmsckcmp}, \mm{boundary}{rmsckboundary}, \mm{exhaustion}{rmscexall}. These auxiliary results lie outside the dependency closure of \texttt{rmfinal}.}

\newpage
\runhead{A quantitative consequence}
\section{Counting corrections with a marked point}\label{sec:count}

We give a further consequence of the two-point argument. It applies even if corrections selected inside and outside a given level are interleaved. This section is a mathematical extension of the checked proof. The new estimate has not been formalized.

\begin{prop}[Corrections in one level]\label{prop:count}
Suppose $0\in\Om\subseteq\D$ is a simply connected domain. Choose $R>0$ with $D(0,2R)\subseteq\Om$. Starting from $(\iota,\id_{\D})$, perform any finite sequence of corrections from Proposition~\ref{prop:correct}, each at an actual omitted point of the current first map. For fixed $L>1$, let $N_L$ count the chosen points in $K_L$, with multiplicity. Then
\[
                  N_L\leq 24L^2\log(8/R).
\]
\end{prop}
\begin{proof}
Choose $x$ with $|x|=R/16$. For every admissible first component $f$ and $z\in[0,x]$, the disk $D(z,R)$ lies in $\Om$. Applying Proposition~\ref{prop:origin} to $w\mapsto f(z+Rw)$ gives $|f'(z)|\leq 8/R$. The line-segment estimate gives
\begin{equation}\label{eq:mark}
                   0<|f(x)|\leq (8/R)|x|=1/2.
\end{equation}
For one correction write $f=B\circ q$ with the parameters of Proposition~\ref{prop:correct}. Suppose the selected point $a$ lies in $K_L$. Put $r=|a|$. By averaging opposite readings we obtain
\[
 H(a)=\frac{1+r^2}{1-r^2}\leq L,\qquad
 \frac{1+r}{1-r}=H(a)+\frac{2r}{1-r^2}\leq 2L.
\]
Consequently $1-b^2=((1-r)/(1+r))^2\geq 1/(4L^2)$. Put $u=\bar\xi q(x)$. Since the new pair also satisfies~\eqref{eq:mark}, formula~\eqref{eq:metric} yields
\[
  1-|m_b(u)|^2\ \geq\ \frac{1}{4L^2}\frac{1-(1/2)^2}{(1+1/2)^2}
                =\frac{1}{12L^2}.
\]
As $f(x)\ne0$, the logarithmic gain satisfies
\[
       \log|q(x)|-\log|f(x)|=-\log|m_b(u)|
                       \geq \frac{1}{24L^2}.
\]
All other corrections increase the modulus as well. Summing and using the initial value $|x|=R/16$ and the upper bound $1/2$ proves the result.
\end{proof}

In particular, an infinite correction sequence must eventually choose its omissions outside each fixed compact subset of $\D$. This conclusion concerns the \emph{chosen points}. It does not assert eventual coverage of each compact set by all the image domains. The estimate also gives no decision procedure for testing membership in an arbitrary domain.

The checked statements \mm{layer}{rmrtscan} and \mm{scanstop}{rmscstop} instead assume a positive lower bound and a multiplicative recurrence for a scalar sequence. Their logarithmic decrement is $1/(8L^2)$. Proposition~\ref{prop:count} works directly with a marked value.

\newpage
\runhead{The proof object}
\section{What the verifiers establish}\label{sec:verification}

The pinned development~\cite{repo} appends ordinary reverse Polish notation proofs to \texttt{set.mm}. The initial syntax check, \mm{syntax}{rmgoalform}, has type \texttt{wff}. The separate assertion \mm{final}{rmfinal} has type \texttt{|-}. Up to line breaks its statement is
{\small
\begin{verbatim}
|- ( ( ( A e. ( TopOpen ` CCfld ) /\ A C. CC ) /\
       ( A =/= (/) /\ ( ( TopOpen ` CCfld ) |`t A ) e. SConn ) )
     -> E. f ( f : A -1-1-onto-> { z e. CC | ( abs ` z ) < 1 } /\
               A C_ dom ( CC _D f ) /\
               { z e. CC | ( abs ` z ) < 1 } C_ dom ( CC _D `' f ) ) )
\end{verbatim}
}
Here \verb|C.| denotes proper inclusion. The topology restricted to $A$ belongs to \texttt{SConn}, whose definition includes path connectedness. The last two clauses require the complex derivative to exist throughout the domain of the map and of its converse. Three typing hypotheses declare $A,f,z$. The distinct-variable conditions separate each pair. There are no essential hypotheses.

\begin{center}
\small
\begin{tabularx}{.98\linewidth}{@{}Xrr@{}}
\toprule
\textbf{Verified database} & \textbf{Project statements} & \textbf{Total proofs}\\
\midrule
\texttt{set.mm} at \texttt{4117c0ced28d} & 0 & 48,618\\
Full extension, 171 modules & 1,205 & 49,823\\
Reachable extension, 151 modules & 966 & 49,584\\
\bottomrule
\end{tabularx}
\end{center}

\linehead{Two routes into the last line.}
The implication \mm{diskbound}{rmdiskbound} uses 625 local statements including itself. Its antecedent is the origin estimate. The proof \mm{final}{rmorigin8} uses 352, also including itself. The routes overlap. The inference \mm{diskbound}{rmfromdisk} accepts that estimate as its sole essential hypothesis. The final proof supplies it. Each reported dependency count concerns the proof stored here, without any minimality claim.

\linehead{Replay.}
Run \texttt{bash tools/replay.sh} at the recorded revision. Native Metamath and ProofScaffold's \texttt{mmverify} check the full database. ProofSession replays every project proof. Dropping the last step of each of six worker submissions and of the final proof is detected in seven negative tests. The extraction script reads the proof tokens again, isolates each local assertion in its own scope, renames local hypotheses and reorders by dependency. Native Metamath verifies this smaller database too.

All 3,090 upstream \verb|$a| frames are preserved, including definitions and syntax. The extension introduces none. The dependency trace includes choice principles, among them \texttt{ax-ac2}, \texttt{ax-cc} and \texttt{ax-dc}. No constructive algorithm follows merely from this existence proof.

\source{\filelink{evidence/report.json}{Full verification record}, \filelink{evidence/core.json}{reachable statements},
\filelink{evidence/contracts.json}{assertion interfaces}, \filelink{tools/core.py}{extraction script}.}

\newpage
\runhead{Context and sources}
\section{What the left inverse changes}\label{sec:context}

In Beardon's proof~\cite{Beardon}, after a bounded embedding one uses holomorphic maps that do not decrease hyperbolic distance between any two points of the embedded domain. In the present argument, a disk-valued left inverse supplies a witness for this property. Indeed, by Schwarz--Pick applied to $g$,
\[
    d_{\D}(y,z)=d_{\D}(g(f(y)),g(f(z)))\leq d_{\D}(f(y),f(z)).
\]
Since $f(0)=0$, maximizing $|f(x)|$ is equivalent to maximizing $d_{\D}(0,f(x))$. This comparison explains the geometry. The verified argument itself uses the composition identity and the elementary inequality~\eqref{eq:metric}. It does not require Schwarz--Pick or a theorem on limits of injective functions.

Deng, Jiang and Zhang~\cite{Deng} study an iterative construction. Our pair can also be iterated. For existence, a single improvement at an extremum suffices. The paired family depends on the chosen embedding of $\Om$ in $\D$. Transferring the final biholomorphism back to $D$ requires no assertion that precomposition with arbitrary source automorphisms preserves the family.

Earlier formal developments include the Isabelle/HOL theory \texttt{Riemann\_Mapping}~\cite{Isabelle}. We make no priority claim for the mapping theorem, the use of two points or the square-root construction. The content of this report is the paired proof, its implementation over a specified Metamath database, and the separate estimate in Section~\ref{sec:count}.

\linehead{Contributions and AI assistance.}
Mingli Yuan developed the arithmetic expression geometry program and the Cayley model, proposed the hyperbolic mapping problem and directed this project. OpenAI Codex assisted with the paired argument, proof construction, checking, literature comparison and the quantitative extension, and drafted the English text. Six agent workers exchanged initial proof tasks through ProofScaffold's host interface. The \filelink{evidence/handoff/receipts.json}{six receipts} cover those tasks. The verification record covers the entire extension. This review draft has not been peer reviewed.

\begingroup
\small
\renewcommand{\refname}{References and artifacts}

\endgroup
\end{document}